\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black,
 pdfauthor={Christopher D. Long},
 pdftitle={A graded counting rule and exact Schubert multiplicities for the inhomogeneous TASEP on a ring}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Sch}{\mathfrak S}
\newcommand{\des}{\operatorname{des}}
\newcommand{\inv}{\operatorname{Inv}}
\newcommand{\DD}{\mathcal D}
\title{A graded counting rule and exact Schubert multiplicities for the inhomogeneous TASEP on a ring}
\author{Christopher D. Long}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Defant proved that the reduced stationary weights of the inhomogeneous multispecies TASEP on a ring are Schubert-positive in two alphabets. We give a finite counting rule for every coefficient. We complete the Vandermonde in his coefficient formula and recover its missing factors by a graded trace. Each graded coefficient counts pairs of Lam's odd source words with two permutation labels. We also prove Defant's multiplicity-free conjecture. For a cyclic representative beginning with $1$, the expansion is multiplicity-free exactly when the inverse permutation has at most one descent. Otherwise an explicit coefficient is $1+q+\cdots+q^t$ for a positive integer $t$ determined by the state. At $q=1$ every multiplicity from $2$ through $n-2$ occurs already among states with two inverse descents.
\end{abstract}

\section{Introduction}
Place the particles $1,\ldots,n$ in clockwise order $w$ on a ring
of $n\ge3$ sites. An adjacent pair $i,j$ in this order with $i<j$
swaps at rate $x_i+u_{n+1-j}$. Lam and Williams~\cite{LW} conjectured
Schubert positivity for a one-alphabet model. Cantini~\cite{C}
introduced the two-parameter families and spectral variables.
Kim and Williams~\cite[Theorem 1.11]{KW} found a product formula in
a pattern-avoiding class and asked for a combinatorial formula in
general \cite[Problem 11.1]{KW}.

We follow Defant~\cite{D}. Write $\bar u_j=u_{n+1-j}$.
Normalize the stationary weights $\psi_w$ by
\[
 \psi_{12\cdots n}=\prod_{1\le i<j\le n}(x_i+\bar u_j)^{j-i-1}.
\]
For $1\le s\le n-2$, let $C_s(w)$ consist of the labels greater than
$s+1$ encountered going clockwise from $s+1$ to $s$. Set
\[
  \eta_w=\prod_{s=1}^{n-2}\prod_{j\in C_s(w)}
                \prod_{i=1}^s(x_i+\bar u_j).
\]
 Defant proved
that $\eta_w$ is the maximal product of jump rates in $\psi_w$ and
that both $\psi_w$ and $\psi_w/\eta_w$ expand nonnegatively in products
$\Sch_\sigma(x)\Sch_\tau(u)$ of ordinary Schubert polynomials.
He gave an intersection-theoretic interpretation and asked for a
combinatorial one. For example, why does the pair $(13452,13542)$
occur twice for the reduced weight of $13524$?

Our answer separates those two occurrences by degree. We restore the
full Vandermonde in Defant's formula by introducing independent letters.
A trace then identifies each new letter with an earlier move variable.
It is essential to take this trace on homogeneous pieces. It yields
a finite sum of products of two ordinary structure constants by
Bergeron and Sottile's substitution theorem~\cite{BS}. For the counting
rule we use Lam's recent odd source words~\cite{L}. Spink and Tewari
give another nonnegative algorithm for ordinary multiplication~\cite{ST}.
The trace reduction is independent of either algorithm.

\subsection{The graded polynomial}
Rotate $w\in S_n$, $n\ge3$, to begin with $1$. Starting from the identity,
rotate the last $H_j$ entries one step to the right at step $j$, where
$2\le H_1\le\cdots\le H_m\le n-1$ and each $h$ occurs at most $h-1$
times. This is the unique encoding in \cite[Section 3.1]{D}, with
$H_j=n-r_j$. Put
\[
 \lambda_j=\#\{i:i+H_i\le j\},\quad p_j=H_j+\lambda_j,\quad
 f_j=p_j-j,\quad c_j=n-j+\lambda_j.
\]
Here $0\le\lambda_j<j$, $f_j\ge0$, and the sequence $c$ is weakly
decreasing because the numbers $i+H_i$ strictly increase. Indeed $j-1-\lambda_j$
counts the earlier indices $i$ with $j-i<H_i\le H_j$, so it is at most
$H_j-1$. Put
$B=\prod_{j=1}^m\prod_{k=1}^{c_j}(x_k+z_j)$. Define an operator on
polynomials in the $z_j$ by
\begin{equation}\label{K}
 K_q(g)=\operatorname{CT}_z
 \frac{g(z)\,\prod_j z_j^{-f_j}\prod_{i<j}(1-z_i/z_j)}
 {\displaystyle\prod_j\prod_{k=1}^{H_j}(1-u_k/z_j)
     \prod_j\prod_{i=1}^{\lambda_j}(1-qz_i/z_j)} .
\end{equation}
Expand each inverse factor as a geometric series. For $m=0$ use the
identity operator. Define
\[
 F_w(q)=K_q(B)=\sum_{\sigma,\tau}c^w_{\sigma,\tau}(q)
       \Sch_\sigma(x)\Sch_\tau(u).
\]
At $q=1$, cancelling precisely the factors with $i\le\lambda_j$
recovers Defant's formula~\cite[Proposition 3.1]{D}, since the remaining numerator has
$j-1-\lambda_j$ linear factors in column $j$ before normalization.
Thus $F_w(1)=\psi_w/\eta_w$ with his conventions. The parameter $q$
grades an algebraic construction. No new stochastic rates are assumed.

\begin{thm}\label{result}
For every $w,\sigma,\tau$, $c^w_{\sigma,\tau}(q)\in\mathbb N[q]$.
In each such polynomial, the coefficient of $q^b$ counts the tuples specified in Section~\ref{ruleSec}.
Summing over $b$ gives the requested two-alphabet count.
More generally, $K_q$ sends every Schubert-positive input in $z$ to a graded
Schubert-positive output in $u$. For this assertion the two flags
$H,\lambda$ may be arbitrary weakly increasing nonnegative integer
sequences with $\lambda_j<j$ and $H_j+\lambda_j\ge j$.
\end{thm}

\subsection{Multiplicity}
Write $\des(v)$ for the number of descents of a permutation $v$.
The following theorem proves \cite[Conjecture 6.1]{D} and gives
an explicit polynomial for a repeated coefficient.

\begin{thm}\label{main}
Take $w$ beginning with $1$. At $q=1$ the expansion of $F_w(q)$
is multiplicity-free if and only if $\des(w^{-1})\le1$.
When $\des(w^{-1})\ge2$, we have $m>a=H_1$. Set
\[
 h=H_{a+1},\qquad e=\max\{j:H_j=h\},\qquad t=\lambda_e .
\]
Then $t\ge1$, and the indices constructed in Section~\ref{witness}
satisfy
\[
 c^w_{\sigma,\tau}(q)=1+q+\cdots+q^t .
\]
\end{thm}
\begin{cor}\label{range}
For each $n\ge4$, every integer from $2$ to $n-2$ occurs as a
coefficient at $q=1$ for a state with exactly two inverse descents.
\end{cor}
\begin{proof}
Use Theorem~\ref{main} with $n-3$ copies of $n-2$ followed by $s+1$ copies of $n-1$,
where $1\le s\le n-3$. Then $t=s$ and the state is
$1,(n-s+1),\ldots,n,3,2,4,\ldots,(n-s)$, omitting any empty interval.
Its inverse descents are $2$ and $n-s$.

\end{proof}

\section{Schubert polynomials and the trace}
We compose permutations from right to left and allow trailing fixed
points. Write $\ell(\rho)$ for the size of
$\inv(\rho)=\{(i,j):i<j,\ \rho_i>\rho_j\}$. The Lehmer code counts
these pairs by first coordinate. Write $\partial_j$ for the divided
difference $(1-s_j)/(z_j-z_{j+1})$, where $s_j$ exchanges adjacent
variables. We use the conventions of Macdonald~\cite[Chapters IV and VI]{Mac}.
In particular $\partial_j\Sch_\rho$ is $\Sch_{\rho s_j}$ for a descent
at $j$ and zero otherwise. The polynomials indexed by permutations
with last descent at most $m$ form an integral basis in the first
$m$ variables \cite[(4.13)]{Mac}. Give the identity last descent zero.

\begin{lem}\label{last}
If $\rho$ is increasing after position $j$ and its $j$th code entry is $b$,
then $\Sch_\rho$ has degree $b$ in $z_j$. Its leading coefficient in
$z_j$ is the Schubert polynomial obtained by sorting positions $j,j+1,\ldots$
of $\rho$ increasingly.
\end{lem}
\begin{proof}
For $b=0$ this follows from the last descent bound on the variables.
Otherwise the last descent is $j$. Put $s=\max\{i:\rho_i<\rho_j\}$
and $v=\rho(j,s)$, with $(j,s)$ a transposition of positions.
The last descent transition, a consequence of Monk's formula \cite[(4.15)--(4.16)]{Mac}, gives
\begin{equation}\label{trans}
 \Sch_\rho=z_j\Sch_v+
 \sum_{\substack{i<j\\ \ell(v(i,j))=\ell(v)+1}}\Sch_{v(i,j)} .
\end{equation}
The tail beyond $j$ remains increasing in each term. The $j$th code
entry of $v$ is $b-1$ and the other terms have $j$th entry at most
$b-1$. Induction proves the claim since sorting from $j$ gives the
same result for $v$ and $\rho$.
\end{proof}

\subsection{Restoring a full Vandermonde}
Take the more general sequences in Theorem~\ref{result} and assume $m>0$.
Write $r=\lambda_m$, $P=p_m$. Form a word $Y$ of length $P$ by
appending, at step $j$, the as yet unused variables up to $u_{H_j}$,
then those up to $v_{\lambda_j}$, in increasing order within each
alphabet. Its first $p_j$ letters form the set
$U_j\cup V_j=\{u_1,\ldots,u_{H_j}\}\cup\{v_1,\ldots,v_{\lambda_j}\}$.
Write $\mathcal A(g)$ for the expression in \eqref{K} with each
$qz_i$ in the denominator replaced by the independent $v_i$.

\begin{lem}\label{open}
Start with $g(y_1,\ldots,y_m)$ in $P$ variables. For $j=m,m-1,\ldots,1$
apply, in order, the divided differences
$\partial_j,\ldots,\partial_{p_j-1}$, where
$\partial_i=(1-s_i)/(y_i-y_{i+1})$. Evaluate the result on $Y$.
This gives $\mathcal A(g)$.
\end{lem}
\begin{proof}
Rewrite the constant term as extraction of $\prod_j z_j^{-1}$ at
infinity with numerator $g(z)\prod_{i<j}(z_j-z_i)$ and denominator
$\prod_j\prod_{s\le p_j}(z_j-y_s)$. This uses
$f_j=p_j-j$. Take distinct indeterminates $y_s$. Partial fractions
in increasing order of $j$ choose an unused letter from the first
$p_j$ slots. Each earlier choice cancels its matching factor in every
later denominator. The weight for choosing $a$ from the current set
$A$ is $\prod_{b\in A\setminus\{a\}}(a-b)^{-1}$.

Compute this sum backwards. The slots before $j$ hold the earlier
choices, and slots $j$ through $p_j$ are the current set. For a
polynomial $G$ symmetric in slots $j+1,\ldots,p_j$, the indicated
divided differences give precisely this weighted sum with each
possible letter brought to slot $j$. Indeed, write $G$ as a polynomial
in $y_j$ over the symmetric functions of the whole block, using
$e_d(A\setminus y_j)=e_d(A)-y_j e_{d-1}(A\setminus y_j)$.
Ordinary univariate interpolation proves the assertion term by term.
The result is symmetric in the entire block, so the symmetry needed
at the preceding step follows from $p_{j-1}\le p_j$. The base case
holds because $g$ uses no slot after $m$. This proves the identity.
\end{proof}

\noindent
On an ordinary Schubert polynomial $\Sch_\nu$ the operators before
evaluation either give zero or a single $\Sch_\gamma$. Denote this
partial map by $D(\nu)=\gamma$. Move the entry at position $j$ to
$p_j$ in the given decreasing order of $j$, aborting unless every swap
removes an inversion. In particular $D$ is injective on its domain.
The resulting index has last descent at most $P$. As usual, the identity
has last descent zero.

\subsection{Closing the trace}
Let $E_b$ be the homogeneous degree $b$ part of
$\mathbb Z[v_1,\ldots,v_r]$. Define a map on this finite free module
with coefficients in $\mathbb Z[u]$ by
\[
 T_{g,b}(a)=\operatorname{pr}_{\deg_v=b}
       \mathcal A\big(g(z)\,a(z_1,\ldots,z_r)\big).
\]
For $r=0$ use $E_0=\mathbb Z$ and $E_b=0$ for $b>0$.

\begin{lem}\label{trace}
For every polynomial $g$,
\[
 K_q(g)=\sum_{b\ge0}q^b\operatorname{tr}(T_{g,b}).
\]
For $g=\Sch_\rho(z_1,\ldots,z_m)$, with last descent at most $m$,
the trace vanishes for
\[
 b>M(\rho):=\sum_{j=1}^m d_j\big(\operatorname{code}_j(\rho)-f_j\big),
 \qquad d_j=\begin{cases}0&\lambda_j=0,\\
                    1+d_{\lambda_j}&\lambda_j>0.\end{cases}
\]
\end{lem}
\begin{proof}
In the monomial basis the trace sums
$[v^\alpha]\mathcal A(gz^\alpha)$ over $|\alpha|=b$.
Multiplication by $q^{|\alpha|}$ and summation replace $v_i$ by $qz_i$
\emph{inside the constant term}. This is a formal identity in $q$,
valid one coefficient at a time.

For finiteness, take a monomial $z^a$ in $g$. A power of $z_i/z_j$
transfers one unit per exponent from $j$ to $i<j$. The $u$ factors
remove units. Constant term balance starts at $a$ and ends at $f$.
The sequence $d$ is nonnegative and weakly increasing by induction.
Every transfer contributing $q$ lowers the weighted sum of units by
at least one. Other transfers and removals cannot increase it. Thus
$b\le d\cdot(a-f)$. Weighting instead by $j$ bounds the total number
of transfers and removals, so only finitely many terms enter.

For completeness, every monomial of $\Sch_\rho$ has weighted degree
at most $d\cdot\operatorname{code}(\rho)$. In the transition \eqref{trans}
at position $s$, first swap with the last smaller entry to form $v$.
Its code loses one at $s$ and is otherwise unchanged. The term
$z_s\Sch_v$ restores that unit. Other terms are $\Sch_{v(i,s)}$
for covers $i<s$. Such a cover increases only the code at $i$ by
$1+k$ and decreases that at $s$ by $k$, where $k$ counts values
strictly between $v_i,v_s$ to the right of $s$. No intermediate
position has such a value. Relative to $\rho$ this moves $1+k$ units
left. Induct on length and, at equal length, on the sum of position
times code entry, which strictly decreases. Extend $d$ constantly
past $m$ if necessary.
\end{proof}
\noindent
The bound concerns each whole trace. Its use to truncate a nonnegative
count is justified by the Schubert basis computation below.

\section{The counting rule}\label{ruleSec}
If $m=0$ there is one empty object for $\sigma=\tau=\mathrm{id}$
and no others. Assume henceforth that $m>0$. Let $a_{ij}^k$ denote ordinary Schubert structure constants.
Take $C$ with code $(c_1,\ldots,c_m,0,\ldots)$, and compose
permutations from right to left. For $\sigma$ put
$\rho=\sigma C$. Return zero unless
\[
 \ell(C)=\ell(\rho)+\ell(\sigma),\qquad
 \ell(\tau)=\ell(\rho)-\sum_j f_j,\qquad
 \operatorname{lastdes}(\tau)\le H_m .
\]

For $m>0$, perform the following finite construction.

\begin{enumerate}
\item Choose $0\le b\le M(\rho)$ and a permutation $\beta$ of length
$b$ with last descent at most $r$. Choose $\nu$ of length
$\ell(\rho)+b$ with last descent at most $m$ for which $D(\nu)=\gamma$
exists. These choices are finite by enumerating weak compositions
as Lehmer codes.
\item Color $Y$ by its alphabets. Append one $u$, then $s$ copies of
$u$ and $s$ copies of $v$, where $s=1+\ell(\gamma)$. Let $A,B'$ be
the resulting color counts. Form $\pi$ by filling the $u$ positions
with $1,\ldots,A$ and the $v$ positions with $A+1,\ldots,A+B'$, each
in order. In $\tau\times\beta$ use blocks of sizes $A,B'$ with fixed
points appended. If either index fails to fit, skip this choice.
\item Choose one Lam odd source word for each of the two triples
\[
 (\rho,\beta,\nu),\qquad
 (\pi,\gamma,(\tau\times\beta)\pi).
\]
Count each tuple $(\beta,\nu,\text{word}_1,\text{word}_2)$ once with
weight $q^b$. Equivalently one may record $\gamma$ in place of $\nu$.
\end{enumerate}

\noindent
Here is the finite word test from \cite[Theorem 1.3]{L}. For a triple
$(i,j,k)$ use two tagged inversion sets of $i,j$ and the inversion
set of $k$. A placement bijects the tagged union to the latter,
sending $(a,b)$ to $(c,d)$ only if $c\le a<b\le d$. Record image
first coordinates by source row, sorting within each row, processing
the two tags in order. Record image second coordinates by source
column in the same manner. These are the source and target words.
Tabulate the parity of placement counts for each word pair. A source
word qualifies precisely when its row lies outside the binary span of
lexicographically earlier rows. This is equivalent to Lam's separating
subset test by elementary linear duality. Each qualifying row contributes once regardless of the number of separating subsets. The parity test is global and
can be expensive.

\medskip\noindent
The formula for the resulting generating function is
\begin{equation}\label{rule}
 \boxed{\displaystyle c^w_{\sigma,\tau}(q)=
  \sum_{b,\beta,\nu}q^b a_{\rho,\beta}^\nu\,
       a_{\pi,\gamma}^{(\tau\times\beta)\pi}.}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{result}]
The diagram of $C$ is a partition. Transposing it in the dominant
double Schubert formula \cite[(6.14)]{Mac} gives $B=\Sch_{C^{-1}}(x;-z)$.
The length-additive splitting \cite[(6.3)]{Mac}
gives $[\Sch_\sigma(x)]B=\Sch_{\rho}(z)$ precisely under the first
length test, and zero otherwise. Indeed $C^{-1}=\rho^{-1}\sigma$.
The length test is equivalent to inversion containment
$\operatorname{Inv}(\rho)\subseteq\operatorname{Inv}(C)$ by counting
pairs on which the two permutations disagree. In particular the last
descent of $\rho$ is at most $m$. The other tests follow from
homogeneity in \eqref{K} and the variables present. In particular,
under the first test
\begin{equation}\label{split}
 [\Sch_\sigma(x)]F_w(q)=K_q(\Sch_\rho).
\end{equation}

Compute the trace in Lemma~\ref{trace} in the basis $\Sch_\beta$ of
$E_b$. This basis consists of indices with length $b$ and last descent
at most $r$, by triangularity in the Lehmer codes. First multiply
$\Sch_\rho\Sch_\beta$ in $z$ to get coefficients $a_{\rho,\beta}^\nu$.
All indices have last descent at most $m$. Apply Lemma~\ref{open}.
On a surviving index the resulting polynomial is $\Sch_\gamma(Y)$.
By Bergeron and Sottile~\cite[Theorem 4.6.1]{BS},
\[
 [\Sch_\tau(u)\Sch_\beta(v)]\Sch_\gamma(Y)
      =a_{\pi,\gamma}^{(\tau\times\beta)\pi}.
\]
Explicitly take their prefix length $P+1$, strictly beyond the last
descent, and padding parameter $s>\ell(\gamma)$, with the first $s$
padding positions assigned to $u$. The extra prefix letter is unused.
The diagonal condition requires the \emph{same} $\beta$ on both sides.
Thus the trace gives \eqref{rule}. Both constants are nonnegative and
Lam's theorem counts them as stated. This proves degreewise positivity
even for the general operator, starting directly with any $\Sch_\rho$.

\end{proof}

\subsection{Examples}
For $w=13524$ and $(\sigma,\tau)=(13452,13542)$, the move heights
are $(2,3,4,4)$ and the word is $u_1u_2u_3u_4v_1$. Here
$\rho=256413$, and the count of \cite[Example 4.6 and Section 6]{D} refines to $1+q$.
The table gives both objects. To keep words compact, coordinates
in the two word columns start at zero here.
\[
\begin{array}{ccccc}\toprule
 b&\beta&\gamma&\text{first word}&\text{second word}\\\midrule
 0 & \mathrm{id}&125463&011122233&1444442234\\
 1 & 21&135462&0111222330&444444412234\\\bottomrule
\end{array}
\]
For another example, $w=15432$ has word
$u_1u_2u_3v_1u_4v_2v_3$ and
$c^{15432}_{2753146,\mathrm{id}}(q)=q+q^2$.
This case requires more than a single block of appended letters.

\section{Exact multiplicities}\label{witness}
We first locate the first nontrivial return of an earlier letter.
If $m=0$ the conclusion is immediate. Otherwise let $a=H_1$.
In a move of height $H$, the last entry $p$ crosses $p-1$ because
$p>n-H+1$ by the bound on repetitions. Indeed the suffix of length $H$ starts with $n-H+1$ before its first rotation, and this entry cannot reach the end before the last allowed rotation. If $p<n$ it also crosses $p+1$.
Thus the inverse descent count increases by one precisely when $p=n$.
More precisely, the move creates the inverse descent $p-1$ and, when $p<n$, removes the inverse descent $p$. The first move takes $n$ to position $n-a+1$. Every later rotation
involving this position or one to its right has height at least $a$.
Consequently the second move of $n$ occurs at step $a+1$, if reached.
This proves the criterion $m>a$ for two or more inverse descents.

For $m\le a$ we have $\lambda_j=0$ throughout. There are no $v$ letters,
so the divided differences in Lemma~\ref{open} send the single
Schubert polynomial in \eqref{split} to zero or to a single Schubert
polynomial. This also follows at $q=1$ from \cite[Theorem 1.11]{KW}
as observed in \cite[Section 6]{D}.

\subsection{Constructing the first index}
Assume $m>a$ and take $h,e,t$ from Theorem~\ref{main}. Put
\[
 k=t+H_t,\qquad L=h+t .
\]
We have $h>a$ by the bound on repetitions, $\lambda_{a+1}=1$,
and $e\le a+h-1<(a+1)+H_{a+1}$. Thus $1\le t\le a$.
Moreover $a+1\le k\le e$, $H_t<h$ (otherwise the block of $h$'s
from $t$ to $k$ is too long), and $\lambda_k=t$.
The steps $a+1,\ldots,k$ all have height $h$.

Write $M_{p\to q}$ for removing the entry at position $p$ and
reinserting it at position $q$, shifting intervening entries. Append
fixed points to permutations as needed. Begin with
\begin{equation}\label{start}
 V=(\underbrace{h,h-1,\ldots,h-a+1}_{a},\
        1,\ldots,h-a,\ h+2,\ldots,L+1,\ h+1).
\end{equation}
For $j=a+1,\ldots,m$ in increasing order, perform
$M_{H_j+\lambda_j\to j}$. Call the result $\rho$ and take
$\sigma=\rho C^{-1}$.

\begin{lem}\label{valid}
This $\rho$ satisfies $\inv(\rho)\subseteq\inv(C)$. After all
steps $j>k$ have been integrated out in \eqref{split}, the permutation
index of the integrand is exactly the one constructed by stopping at $k$.
\end{lem}
\begin{proof}
For $a<j\le k$ the selected positions have the following description.
When $\lambda_j$ increases to $s$, the chosen value is $h+s+1$, a new
maximum. At a step without an increase, the chosen value is the largest
unused member of $1,\ldots,h-a$. Indeed, the list after the already
chosen positions consists of the remaining small values in order, then
the as yet unchosen values in $h+2,\ldots,L+1$, then $h+1$ and the
fixed tail. The first $h+\lambda_j$ slots include exactly the chosen
entries, the available small values and, at an increase, the next
large value. There is enough room since $k-t=H_t<h$.
At step $k$ the tail after $k$ is therefore increasing.

For $j>k$ the tail stays increasing, so the selected entry has code
$H_j+\lambda_j-j=f_j$. The assertion about integration follows
successively from Lemma~\ref{last}. At the last remaining
position $j$ the Schubert degree there is $f_j$, and all other
factors involving $z_j$ after $z_j^{-f_j}$ have only nonpositive
powers with constant coefficient one. Only the leading coefficient
survives, undoing the insertion at $j$. This argument concerns
$K_q(\Sch_\rho)$ and uses no assumption about inversion containment. At any new increase of $\lambda$
after $k$ the selected position is strictly beyond all earlier selection
positions and beyond $L+1$, since such a step has $H_j>h$.
It supplies a new maximum. All chosen values are at most
$n+\lambda_m$, and the tail after $m$ is increasing.

Finally the code of $C$ selects the $(n-j+1+\lambda_j)$th unused
number at step $j$. At $j=1$ and each increase of $\lambda$ this
is $n+\lambda_j$, a new maximum. Otherwise it is a new minimum among
selected entries, namely $c_j+1$. This follows by induction since the
selected set is an interval. The remaining tail begins with
$1,\ldots,c_m$, followed by integers greater than $n+\lambda_m$.
Thus the only restrictions on inversions inside the prefix are the
new maxima, and every prefix position in $C$ inverts the first
$c_m$ tail positions. Since $m+c_m=n+\lambda_m$, the increasing tail
of $\rho$ has all positions beyond $m+c_m$ fixed.
These facts give the desired inclusion.
\end{proof}

\subsection{The repeated letters}
In variables $y$, write $\DD_{j,p}$ for applying, in order, $\partial_j,\partial_{j+1},\ldots,\partial_{p-1}$.
On Schubert indices this moves the entry at $j$ to $p$
if each swap removes an inversion, and gives zero otherwise. Define
$\mathcal P$ by applying $\DD_{j,H_j}$ for $j=a,a-1,\ldots,1$ in that order.

\begin{lem}\label{copy}
With the index $\sigma$ just constructed,
\begin{equation}\label{copyeq}
 [\Sch_\sigma(x)]F_w(q) =
 \mathcal P\big(\Sch_V(y_1,\ldots,y_h,qy_1,\ldots,qy_t)\big)
 \big|_{y=u}.
\end{equation}
The substitution of the last $t$ arguments precedes $\mathcal P$.
\end{lem}
\begin{proof}
Use Lemma~\ref{valid} to stop at $k$ and denote the resulting
index by $\rho'$. Apply the trace lemma to this shortened problem.
Now $r=t\le a$, $P=h+t$, and $Y=(u_1,\ldots,u_h,v_1,\ldots,v_t)$,
since all the returns begin at step $a+1$ of height $h$. For each
$\alpha\in\mathbb N^t$, compute $\mathcal A(z^\alpha\Sch_{\rho'})$
as in Lemma~\ref{open}. The operators with $j=k,\ldots,a+1$
leave $y^\alpha$ untouched and undo the insertions in the index,
as each selected entry was larger than every entry it crossed.
Thus the result before the prefix operators is
\[
 y^\alpha\Sch_V(y_1,\ldots,y_h,v_1,\ldots,v_t).
\]
The prefix operators act only in the first $h$ slots. Consequently
the monomial trace is
\[
 \left.\mathcal P\left(
 \sum_{\alpha\in\mathbb N^t}q^{|\alpha|} y^\alpha
 [v^\alpha]\Sch_V(y_1,\ldots,y_h,v_1,\ldots,v_t)
 \right)\right|_{y=u}.
\]
The finite sum inside the parentheses makes precisely the substitution
in \eqref{copyeq}.
\end{proof}
\subsection{Counting the contributions}
Let $B_0$ be the permutation formed from the first $h$ entries of $V$
by appending $h+1$. For $0\le l\le t$ form $B_l$ by adding one to the
first $l$ entries of $B_0$ and subtracting $l$ from its last entry.
For $l\ge1$, $B_l$ is obtained from $B_{l-1}$ by interchanging
positions $l,h+1$, whose values are consecutive and increasing.
Define $\tau$ by starting from $B_t$ and applying $M_{j\to H_j}$ for
$j=a,a-1,\ldots,1$.

\begin{lem}\label{count}
The coefficient of $\Sch_{B_t}$ in
$\Sch_V(y_1,\ldots,y_h,qy_1,\ldots,qy_t)$ is $1+q+\cdots+q^t$.
\end{lem}
\begin{proof}
First use independent final variables $v_1,\ldots,v_t$.
Apply \eqref{trans} at positions $r=L,L-1,\ldots,h+1$.
At each stage the entry at $r$ is $r+1$, the entry at $r+1$ is a
value $b\le h+1$, and later positions are fixed. The transition fixes
$r+1$ and puts $b$ in position $r$. It then either records the factor
$v_{r-h}$ or exchanges $b$ with a smaller value at $i\le h$ by a
Bruhat cover. The new value at position $r$ is passed to the next
stage. Indeed, the intervening positions $h+1,\ldots,r-1$ have
values at least $h+2$, so none can participate in a cover.

The available exchanges depend only on the first $h$ entries and $b$.
Thus any sequence of $l$ exchanges can be placed at an arbitrary
$l$-subset of the $t$ stages. The complementary factors sum to
$e_{t-l}(v_1,\ldots,v_t)$, the elementary symmetric polynomial. For
each such exchange sequence with endpoint $A$ we therefore get one term
\[
 q^{t-l}e_{t-l}(y_1,\ldots,y_t)\,\Sch_A(y_1,\ldots,y_h)
\]
after repeating the arguments. By the elementary Pieri rule
\cite[Theorem 1, II]{S}, the resulting expansion is multiplicity-free
for this term. Its endpoints are obtained by $t-l$ successive covers
$(i,j)$ with $i\le t<j$ and distinct left indices $i$.

To reach $B_t$, each of the first $t$ positions must increase by one.
There are exactly $t$ operations, each increasing at most one such
position. Thus every exchange in the transition must increase one of
these positions by one. Starting at $b=h+1$, this forces the successive
positions $1,\ldots,l$, and the endpoint is $B_l$. Conversely all these
exchanges are covers since the values are consecutive. The remaining
covers $(l+1,h+1),\ldots,(t,h+1)$ satisfy Pieri and give $B_t$.
Every $l=0,\ldots,t$ consequently contributes exactly $q^{t-l}$.
\end{proof}

\noindent
The first $a$ entries of $B_t$ decrease and are larger than all entries
in positions $a+1,\ldots,h$. Therefore $\mathcal P\Sch_{B_t}=\Sch_\tau$,
since no move passes position $h$. On surviving Schubert indices
$\mathcal P$ is injective, being a fixed product of position swaps.
Lemmas~\ref{copy} and~\ref{count} now prove Theorem~\ref{main}.

\noindent{\bfseries A family with growing multiplicity.}
At the endpoint $s=n-3$ of Corollary~\ref{range}, the formulas give
\[
 w=(1,4,5,\ldots,n,3,2),\quad
 \sigma=(1,n,2,\ldots,n-1),\quad
 \tau=(1,4,5,\ldots,n,2,3).
\]
Indeed the first $a=n-2$ entries of $\rho$ are $n-1,\ldots,2$,
the next $n-3$ are $n+1,\ldots,2n-3$, and the remaining nonfixed
entries are $1,n$. The corresponding entries in $C$ start with
$n,\ldots,3$, have the same next block, and end in $1,2$.
Moving the entries of $B_t$ as above gives the stated $\tau$.
In particular the coefficient is $n-2$ even with just two inverse descents.

\section{Other weights and verification}
\medskip\noindent{\bfseries Restoring all jump rates.}
In Defant's notation $\eta_w=\prod_{p,k}(x_p+u_k)^{e_{pk}}$.
By \cite[Lemma 4.4]{D}, each level set $e_{pk}\ge l$ is a Young
diagram. Its factor is a dominant double Schubert polynomial with the
second alphabet negated. Split it by length-additive factorizations as
above. Multiply the resulting terms successively in each alphabet by
Lam's rule, keeping intermediate indices. This counts every coefficient of
$\eta_w F_w(q)$, specializing to the original stationary weight at $q=1$.
Expanding the final Schubert polynomials by the positive transition
\eqref{trans} therefore gives a weighted combinatorial formula in the sense of
Kim and Williams~\cite[Problem 11.1]{KW}.

\medskip\noindent{\bfseries Spectral parameters.}
In \cite[Proposition 3.3]{D}, divide $G_w/\eta_w$ by the outside
factors $\prod_c Q_{w,c}(t_c)$ as a formal series. The remaining
formula is $\prod_c P_{p_c}(t_c)$ times the operator at one on
$B\prod_c\prod_{i\le q_c}(1-t_c z_i)^{-1}$, using Defant's site
indices $p_c,q_c$. Every inserted coefficient is a complete symmetric
polynomial on an initial segment of $z$, and each outside coefficient
is elementary on an initial segment of $x$. Both are covered by the Pieri rules \cite[Theorem 1]{S}. Thus the stripped series has a positive two-alphabet count, also
with $K_q$ in place of $K_1$. The original unstripped series can have
negative coefficients \cite[after Theorem 2.5]{D}.

\paragraph{Computational checks.}
All proofs above are independent of computation. As checks, for
$3\le n\le5$ we expanded \eqref{K} directly by descending move index
and compared this with the homogeneous trace computed using polynomial
divided differences. The results agreed for all $1{,}146$ choices of
state (up to rotation) and length-eligible first index. After setting
$q=1$ and restoring $\eta_w$, the weights satisfied the polynomial
stationarity equations, including the cyclic edge, with the stated
normalization. We checked the word construction on all length-compatible
triples in $S_4$ and the explicit graded witness on all $768$ states
beginning with $1$ with at least two inverse descents for $n\le7$.

\paragraph{AI disclosure.}
ChatGPT was used for mathematical exploration, proof development,
drafting, reference checks and the computational tests. The text
was primarily generated by AI.

\clearpage
\begingroup\raggedright

\endgroup
\end{document}